\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{navy}{HTML}{18374A}
\definecolor{teal}{HTML}{006F68}
\definecolor{gray}{HTML}{4A6170}
\definecolor{pale}{HTML}{E8F4F2}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdftitle={Optimal and near-optimal covers by five and six queens},pdfauthor={Gabriel Arellano (project contributor)}}
\usepackage{mathtools}

\newcommand{\calF}{\mathcal F}

\newcommand{\focus}[1]{\par\medskip\noindent\begingroup\setlength{\fboxsep}{9pt}\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{navy}\sffamily #1}}\endgroup\par\medskip}
\newcommand{\parttitle}[1]{\par\bigskip\noindent{\color{navy}\sffamily\Large\bfseries #1}\par\medskip}
\newtheorem{theorem}{Theorem}

\newcommand{\repo}{https://github.com/gabrielareto/queens-lab}
\newcommand{\rev}{db22a53360a2f74380dd8644102a1102e18f3d2c}
\newcommand{\file}[2]{\href{\repo/blob/\rev/#1}{#2}}
\newcommand{\code}[2]{\href{\repo/tree/\rev/#1}{#2}}
\begin{document}
\color{navy}
{\noindent\sffamily\bfseries\fontsize{24.88}{28}\selectfont Optimal and near-optimal covers\\by five and six queens\par}
\medskip
\noindent{\sffamily\large Gabriel Arellano}\quad{\small\sffamily Project contributor\enspace$\cdot$\enspace
\href{https://orcid.org/0000-0003-3990-5344}{ORCID 0000-0003-3990-5344}\enspace$\cdot$\enspace
\href{https://scholar.google.es/citations?user=aUp3K7wAAAAJ&hl=es}{Google Scholar}}
\par\noindent{\small\sffamily AI-generated arguments, code and text. See \hyperref[credits]{contributions and verification}.}
\medskip

\noindent\textbf{Abstract.}
Place five or six queens on distinct squares, allowing attacks, and count the
union of their closed neighbourhoods. We determine all placements at each of
the top three possible integer scores from side 9 for five queens and side 13
for six. The score one below the maximum disappears permanently at sides
15 and 24, respectively. We compute the least sides for nonattack, stabilization
within each parity and persistence of a single optimum. On side 17 a dilation
doubles the number of five-queen optimizers from ten to twenty. On side 21 a
six-queen corner pattern beats the eventual family by one. Two finite searches
and a geometric induction give a computer-assisted proof. The passage from
specified finite inputs to all sides from 48 is formalized in Lean.

\parttitle{1\quad Three different transitions}
On the board of side 12 a set of five queens already maximizes coverage
on every subsequent board when kept in place. The eventual formula for
the score starts at 13. The full set of winners continues changing until
18. This difference matters when a table of optimal examples is used
to predict behaviour on larger boards.

Use the centred board $B_n=I_n^2$ of \cite{AJKL}, with
$I_n=\{-\lfloor(n-1)/2\rfloor,\ldots,\lfloor n/2\rfloor\}$.
For a set $P$ of $q$ cells let $c_n(P)$ count cells sharing a row, column,
sum or difference with a cell of $P$. This includes the queens themselves.
Taking whole lines gives the same union as ordinary ray attacks with occupied
squares included. A blocked ray meets a queen covering the continuation.
Count distinct sets separately, even if related by a symmetry.

Let $U_q(n)$ be the maximum over all sets and $M_q(n)$ the maximum over
independent sets, whose queens are pairwise nonattacking. Write
\[
 \calF_j(q,n)=\{P\subset B_n:|P|=q,\ c_n(P)=U_q(n)-j\}.
\]
An empty family is meaningful. We study exact integer deficits $j=0,1,2$.

\focus{At side 23 six queens can leave 135, 136 or 137 squares free.
At side 24 they can leave 158 or 160, but never 159. This gap of one
missing value persists at every larger size.}

The general bounds in \cite{Prev} imply eventual stabilization. Here we
locate the last exceptions and count the placements, including near-optima.
The finite data and proofs below suffice without assuming the general theorem.
\newpage
\parttitle{2\quad Exact results}
Let $e=n\bmod2$. In each range below $U_q=M_q$. None of these equalities
alone rules out attacking ties.
\begin{theorem}\label{main}
The common maximum is given by the following table, with entries in order
of increasing side when a list is given.
\[
\begin{array}{cll}
\toprule
q& n & U_q(n)=M_q(n)\\ \midrule
5 & 9,\ldots,11 & n^2\\
  &12&134\\
  &n\ge13&20n-108+e\\[2pt]
6 &13,\ldots,21&165,186,209,231,255,277,301,323,347\\
  &n\ge22&24n-158\\
\bottomrule
\end{array}
\]
The three exact families are constant within each parity from the sides
shown below. All their placements are independent there. The table gives
their sizes, with every image counted once.
\[
\begin{array}{ccrrr}
\toprule
q&\text{side}&|\calF_0|&|\calF_1|&|\calF_2|\\\midrule
5&\text{even},\ n\ge18&40&0&16\\
5&\text{odd},\ n\ge19&10&0&48\\
6&\text{even},\ n\ge24&32&0&84\\
6&\text{odd},\ n\ge25&32&0&80\\\bottomrule
\end{array}
\]
For five queens $\calF_1$ is empty and $\calF_2$ nonempty on every side
from 15. For six this holds from 24. Both starting sides are least possible.
\end{theorem}

For $t=0,1,2$, let $N_1(q,t)$ be the least side from which all placements
in the first $t+1$ families are independent. Let $N_2(q,t)$ be the least
side from which $\calF_j(q,n)=\calF_j(q,n+2)$ for every $j\le t$ at
every subsequent $n$, including the starting side. Use $N_4^{\rm con}$
for the least side from which one fixed placement wins on every consecutive
side. In \cite{Prev} stabilization concerns the union of the levels
through $t$. Here we ask for equality level by level. Both conventions
give the same cutoffs below.
\begin{theorem}\label{cuts}
The least cutoffs are as follows. Triples list $t=0,1,2$ in order.
\[
\begin{array}{ccccc}
\toprule
 q&N_1&N_2&N_4^{\rm con}&\text{permanent winners from }N_4^{\rm con}\\
 \midrule
 5&(10,10,13)&(18,18,18)&12&2\\
 6&(14,14,15)&(22,24,24)&22&16\\
\bottomrule
\end{array}
\]
\end{theorem}
The full lists of coordinates are specified constructively by the
finite enumeration in Section 4, using only two final sides to represent
the infinite remainder. A compact \file{results/bands/second_check.csv}{table}
records all intervening counts, attacks, equality tests and intersections.
\newpage
\parttitle{3\quad Two exceptional odd boards}
The discussion of cover-fundamental solutions in \cite[pp.~15--17]{AJKL}
gives ten five-queen optimizers for odd sides from 17, and four
eight-member six-queen classes covering 346 on side 21. The two boundary
cases behave differently. The first has an extra tie. The second has a
better score. These observations concern the examples and starting sides,
leaving the general existence results intact.

\textbf{Five queens.}
Consider the two sets
\[
 \begin{split}
 P&=\{(-2,-2),(-1,0),(0,2),(1,-1),(2,1)\},\\
 Q&=\{(-2,-1),(-1,2),(0,0),(1,-2),(2,1)\}.
 \end{split}
\]
The orbits of $P,Q,3P,3Q$ under the eight symmetries of the odd board
are disjoint and have sizes $8,2,8,2$. Indeed $P$ has trivial stabilizer,
$Q$ has the four rotations, and radius and presence of the centre
distinguish the four orbits. Both patterns and their dilates are independent.

Here is a hand count at side 17. The rows and columns contribute
$5\cdot17+5\cdot12=145$ in each case. For $P,Q$ the remaining indices
on both axes are $\pm3,\ldots,\pm8$. Each sum or difference label $d$
has $2(6-|d|)$ residual hits, since opposite or equal signs, respectively,
are required. The two families of hits are disjoint.
For $3P,3Q$, the occupied indices are precisely the multiples of three.
The remaining indices form two residue classes, each of size six.
An equal-residue pair can give only a difference hit and opposite residues
only a sum hit. Each label $3d$ again has $2(6-|d|)$ hits, by pairing
the two identical or reflected arithmetic progressions. The sums of
absolute values over the two label families are $10+6$ for $P$ and
$8+8$ for $Q$. Thus all twenty score
\[
 145+2(60-16)=233 .
\]
At side 19 the dilates have 165 axis hits, the same 88 residual hits and
four new corner hits, giving 257 against 273 for the undilated sets.
No cell with just one index divisible by three can add a diagonal hit.

\textbf{Six queens.}
The set $\{(-10,-10),(-2,3),(-1,0),(0,2),(1,-1),(2,1)\}$ scores 347
on side 21, but only 389 on side 23 against 394. Its eight images are disjoint from the eight images
of the example in \cite{Prev}. Together they give all sixteen optima. The number 347 already appears in
\cite[item 216]{Triangle}. Section 4 proves optimality and completeness.
A short \file{results/bands/check_dilates.py}{direct check} tests these scores
without using the optimizing searches.
\newpage
\parttitle{4\quad Finite computation}
For each row of Theorem~\ref{main} through side 49, use its predicted
maximum $B$ as a falsifiable target. Enumerate \emph{all} sets of $q$
distinct cells covering at least $B-2$, allowing attacks. Reject the
prediction if any hit beats $B$ or if no independent hit reaches $B$.
For a partial placement write $D$ for the remaining shortfall from $B-2$,
$r$ for the number of missing queens, and $g_i$ for the number of
currently uncovered cells in the shadow of a remaining square $i$.
The sum of these gains over any completion bounds its true gain from above.

\textbf{Fixed order, without symmetry.}
In \file{results/bands/second_check.cpp}{the first search} each square
has a bit mask built by eight rays. At each node branch on every square $i$
with $rg_i\ge D$. Remove $i$ and any earlier square that also passed
this test. Retain earlier squares of lower gain. If $r\ge2$ remove
any other $j$ for which
\[
 g_i+g_j+(r-2)\max_s g_s<D .
\]
All gains in this inequality refer to the parent. Every successful
completion has a first member satisfying the average test, and all
its other members pass the second inequality in the retaining direction.
It survives in precisely this branch. Iterate with the covered union
updated. For $r=1$ emit every successful last choice. These rules remain
valid when $D\le0$.

\textbf{Ranked order and symmetry.}
The \file{results/bands/symmetric_check.cpp}{other implementation}
constructs coverage by coordinate tests. A member of largest initial
score $g$ can be sent by symmetry into $0\le x\le y\le(n-1)/2$ in
zero-based array coordinates. The other members have initial score
$h\le g$ with $(q-1)g+h\ge B-2$.
Thereafter rank by decreasing current gain, breaking ties by index.
If $i$ is the first member of a successful completion, the top $r$ gains
in the suffix starting there sum to at least $D$. Any further member
$j$ satisfies $(r-1)g_i+g_j\ge D$. Both bounds decrease along the
corresponding loops. Keep that suffix after $i$, apply the pair bound,
and rerank on descent. Expand hits under all eight symmetries, removing
duplicates. In centred coordinates reflection is $x\mapsto1-e-x$.

\textbf{Comparison.}
The \file{results/bands/compare_checks.py}{comparator} requires equality
of the two sets of sets on each board. It recounts scores by testing cells
outside the occupied axes against the diagonal labels and checks all
four projections for attacks. The $41+37=78$ cases yielded $14{,}762$
placements in the three levels combined. No hit exceeded $B$ and each
maximum had an independent witness. Hence the finite assertions on
scores follow. Both searches have fixed depth at most six, with at most
$O(n^{12})$ ordered choices before pruning and polynomial work per node.
\newpage
\parttitle{5\quad Passage to every larger side}
Write $B_1=4n-3$, $B_2=8n-20$, $B_3=12n-43-e$, $B_4=16n-72$ and
use the linear formulas of Theorem~\ref{main} as $B_5,B_6$. The
following argument also specifies the finite inputs for the Lean proof.

\textbf{Auxiliary upper bounds.}
An interior set of $q$ queens loses at most $8q$ cells on deleting the
frame, since each of its $4q$ lines loses two. For independent queens
with a queen on the edge, take it as origin on the top edge, with positive
first coordinate pointing inward. Each other queen $(x,v)$ shares with
it at least the three cells
\[
 (x,0),\quad (0,v),\quad (|v|,v).
\]
They lie on the board and are distinct across the other queens by
independence. Thus removing this edge queen loses at most
$3n-2-3(q-1)=3n-3q+1$ cells. For $q=2,3,4$ the independent upper
bounds $B_q$ hold on sides 15 and 16 by
\file{results/coverage/pair_check.csv}{finite checks}. Starting at 17,
induct on $q$ and then by parity on $n$. The edge bounds are respectively
$7n-8$, $11n-28$ and $15n-54-e$, each at most $B_q$.
The interior bound follows from $B_q(n)-B_q(n-2)=8q$.
Here $B_1$ follows by summing the four line lengths and removing the
three repeated copies of the queen.

\textbf{Excluding attacks and edges.}
If two queens attack, removing one leaves their common line covered and
loses at most $3(n-1)$ cells. Thus for $n\ge50$ the bounds through
$q=4$ hold unrestrictedly by induction, since
$B_{q-1}+3(n-1)<B_q$ for $2\le q\le4$.
Now treat five queens and then six. At the same side, the gaps below $B_q$
from the two removal bounds are
\[
\begin{array}{ccc}
\toprule
q&B_q-B_{q-1}-3(n-1)&B_q-B_{q-1}-(3n-3q+1)\\ \midrule
5&n-33+e&n-22+e\\
6&n-47-e&n-33-e\\\bottomrule
\end{array}
\]
Both gaps are at least three. Every set scoring at least $B_q-2$
is therefore independent and interior. Removing the frame retains
a score of at least $B_q(n-2)-2$.

\textbf{Exact reverse passage.}
At sides 48 and 49 all sets in these levels are independent with all
coordinates of magnitude at most five. Their diagonal offsets are at
most ten in magnitude, so all crossings of nonparallel lines lie in
$[-15,15]^2$. Each new frame adds exactly $8q$ distinct hits.
Thus every smaller candidate persists and every larger candidate arises
this way, with unchanged deficit. Induction preserves the box, the
maximum and every level in both directions.
\newpage

\parttitle{6\quad Locating the least sides}
The induction in Section 5 reduces all later comparisons to the finite
record. The following boundary data give both the transition and the
failure immediately before it. Column $a_j$ counts sets at deficit $j$
containing at least one attacking pair. The last column counts sets
winning on every side starting with the indicated one.
\[
\begin{array}{ccrrrrrrrr}
\toprule
q& n& U_q & |\calF_0| &|\calF_1|&|\calF_2|&a_0&a_1&a_2&\text{common}\\
\midrule
5&9&81&114&560&7012&22&344&4776&0\\
&10&100&8&0&88&0&0&0&0\\
&11&121&2&0&0&0&0&0&0\\
&12&134&56&48&200&0&0&8&2\\
&13&153&66&32&72&0&0&0&10\\
&14&172&112&16&24&0&0&0&10\\
&15&193&20&0&136&0&0&0&10\\
&16&212&80&0&32&0&0&0&10\\
&17&233&20&0&48&0&0&0&10\\
\midrule
6&13&165&72&0&32&8&0&32&0\\
&14&186&64&32&144&0&0&32&0\\
&15&209&80&0&128&0&0&0&0\\
&16&231&48&64&32&0&0&0&0\\
&17&255&16&0&16&0&0&0&0\\
&18&277&32&16&16&0&0&0&0\\
&19&301&16&0&0&0&0&0&0\\
&20&323&32&48&0&0&0&0&0\\
&21&347&16&32&0&0&0&0&0\\
&22&370&32&32&100&0&0&0&16\\
&23&394&32&16&80&0&0&0&16\\
\bottomrule
\end{array}
\]

For each $t$ the last positive sum of $a_0,\ldots,a_t$ gives the side
immediately before $N_1$. For five queens there are twenty optimizers
at 17 against ten at 19. For six there are sixteen at 21 against
thirty-two at 23. The six-queen optima agree at 22 and 24, and at
every pair two apart thereafter. But at 23 the three counts are
$(32,16,80)$ against $(32,0,80)$ at 25. These comparisons prove minimality
also for the cumulative version of $N_2$ in \cite{Prev}.

For persistence, intersect the optimizing sets from side 49 backwards.
For starts at or below 48 both stable parities occur, so this is the
infinite intersection. The set $P$ of Section 3 works from 12, and
$P\cup\{(4,-3)\}$ works for six from 22. The preceding intersections
are empty. Finally, at sides 14 and 23 respectively there are placements
of deficit one. The tables and the exact transfer prove all assertions
of Theorems~\ref{main} and \ref{cuts}. \hfill$\square$
\newpage
\parttitle{7\quad Reproduction and limits}
The \code{results/bands}{evidence directory} at the linked revision contains
the programs, the table and a description of its fields. Use Python 3.10+
and a C++17 compiler. From the repository root run
\begin{verbatim}
python3 results/bands/check_dilates.py
python3 results/coverage/verify.py --full
python3 results/bands/compare_checks.py
\end{verbatim}
The first command verifies the exceptional witnesses only. The second
includes the auxiliary independent bounds via two methods. One ranks
current gains. The other, \file{results/coverage/pair_check.cpp}{a ray search},
places a queen nearest any edge in a canonical sector. Other queens lie
within the same margin, on strictly later rows by independence. Their
last two individual gains bound their joint gain. The third command
performs both unrestricted searches and compares exact families.
The input predictions are convenient cutoffs. The assertions require
both attainment and exclusion above the cutoff.

\textbf{Formal scope.}
The Lean 4 theorem \file{lean/SixBands.lean}{\texttt{Queens.SixBands.sharp\_tail}}
takes six auxiliary upper bounds and four finite cases at sides 48 and 49.
For each of those four cases the premise requires the unrestricted
maximum and independence and confinement to $[-5,5]^2$ for the top three
levels. It proves these properties at every side from 48 and pointwise
equivalence of the level predicates under a two-step enlargement.
An injective labelling of a set suffices since the predicates ignore
order. The ten finite inputs, program correctness, counts and least
cutoffs are outside this formalization.
The \file{lean/pair-review.md}{check record} describes kernel replay,
comparison of the statements and limitations.

\textbf{Relation to earlier work.}
Agrawal et al.\ \cite{AJKL} introduce the unrestricted problem and
display the eventual configurations. The equal eventual counts here
are consistent with their examples beyond the exceptions in Section 3.
King \cite{King} already described the central five-queen pattern. The
individual coverage sequences and the joint table \cite{Triangle}
contain many of the numerical values. Our predecessor \cite{Prev}
gives the order of growth of the thresholds, the four-queen formula
and a six-queen witness at 21. The emphasis here is on exhaustive
families, exact cutoffs and the gap below the optimum.

For an independent placement the number of legal insertions is
$n^2-c_n(P)$. Wherever all three families are independent, their counts
therefore describe the first three integer levels of the distribution
of that number. Elsewhere subtract $a_j$ from each family size since
$U_q=M_q$ on the tested ranges. No total count of placements or
normalizing probability is needed.
\newpage
\phantomsection\label{credits}
\parttitle{Contributions, AI use and verification}
\noindent\textbf{Gabriel Arellano.}
Arellano initiated a study of nonattacking queens through the union of
the squares excluded by individual queens. In his earlier R work he
indexed squares by concentric frames and computed the single shadow on
frame $j$ as $3n-2+2(j-1)$, counting the outside frame first. He also
studied overlapping shadows and the free cells left for another queen.
These choices explain the use of closed neighbourhoods and of vacancies
in Section 7. He asked to recover the earlier boundary arguments, to
separate the enumeration cost from the formulas and to pursue exact,
independently usable intermediate results. He selected this follow-up
and requested targeted formal verification.

\textbf{Mathematical development and implementation.}
OpenAI's ChatGPT developed the arguments, generated the search code and
Lean proofs, ran the checks and wrote the text. The earlier project
calculation combined the three shared cells per neighbouring queen with
finite bounds for independent placements. It found the six-queen corner
example and the first vacancy frequencies. For this paper ChatGPT agents
extended the search to unrestricted deficits zero through two for both
queen counts, compared a fixed-order search with one using symmetries,
identified the dilations at side 17 and checked the two corner orbits.
They formalized the induction from ten finite inputs and compared the
exported statements. The geometric questions and previous examples come
from \cite{AJKL}. The known value 347 and earlier four-queen work are
separated from the present claims above.

\textbf{Verification limits.}
The programs differ algorithmically but share a union bound and AI
provenance. Tables derived from external generating functions play no
role in the proof. Neither independent human verification nor a human
review of the formal specification is documented. Arellano is the project
contact. Prior model versions, costs and run times are incompletely
recorded. We make no priority claim.

\end{document}